\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[OT1]{fontenc}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue]{hyperref}
\setlist{itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\N}{N}
\newcommand{\cL}{\mathcal L}
\newcommand{\cH}{\mathcal H}
\newcommand{\cR}{\mathcal R}
\newcommand{\ov}{\overline}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\SU}{SU}
\newcommand{\UT}{\widetilde U}

\title[Exotic smooth structure detected by a state sum]{Exotic smooth structure
detected by\\ a four-dimensional state sum}
\author{Gerald H\"ohn}
\address{Department of Mathematics, Kansas State University, Manhattan, KS 66506, USA}
\date{November 2026}

\begin{document}

\begin{abstract}
We show that a state sum on triangulations distinguishes two closed
$4$-manifolds that are homeomorphic but not diffeomorphic. The state sum is
the bosonic shadow, at trivial fermionic background, of the construction of
Tata, Kobayashi, Bulmash and Barkeshli for the even part of $\SU(2)_6$ with
its time-reversal symmetry: a sum over labellings of the triangles and
tetrahedra of a triangulation, weighted by products of $F$- and $R$-symbols
and time-reversal phases.
We prove that it is invariant under Pachner moves, deriving all Pachner
identities from fifteen computationally verified isometry identities for a
single $4$-simplex and one closed contraction, and that it is independent of
the branching and of the orientation frames. It is therefore an invariant of closed PL $4$-manifolds,
orientable or not. Its reduction to $\F_{113}$ is multiplicative under
connected sums and takes the values $83$ and $30$ on two homeomorphic
manifolds. Regina's documented constructions identify these with Kreck's
manifolds $\RP^4\#K3$ and $\RP^4\#11(S^2\times S^2)$.
To our knowledge this is the first separation of a closed exotic pair
obtained from direct tensor contractions of a finite local
Pachner-invariant state sum and a proved gluing formula.
\end{abstract}

\maketitle

\section{Introduction}

Kreck showed that $\RP^4\#K3$ and $\RP^4\#11(S^2\times S^2)$ are homeomorphic
but not diffeomorphic \cite{Kreck}. We show that these two manifolds are
distinguished by a \emph{state sum}: a sum over labellings of the triangles
and tetrahedra of a triangulation by a finite set, weighted by a product of
local factors, one for each simplex, and unchanged under Pachner moves.

\subsection{The result}
Let $X_R$, $X_H$ and $X_K$ be the triangulations \texttt{rp4()},
\texttt{s2xs2()} and \texttt{k3()} of the class \texttt{Example4} in
Regina~7.4.1 \cite{Regina}; their isomorphism signatures are given in
Section~\ref{sec:topology}. Their $f$-vectors are
\[
 (3,8,12,10,4),\qquad (5,6,14,15,6),\qquad (24,27,108,135,54).
\]
These are generalised triangulations: faces of the same pentachoron may be
identified. Put
\[
 M_0=X_R\#\underbrace{X_H\#\cdots\#X_H}_{11},\qquad M_1=X_R\#X_K .
\]

\begin{theorem}\label{thm:main}
Let $B_{113}$ be the invariant of closed PL $4$-manifolds defined in
Section~\ref{sec:statesum}, with values in $\F_{113}$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $B_{113}(X_R)=99$, $B_{113}(X_H)=2$ and $B_{113}(X_K)=99$.
\item $B_{113}(M\#N)=B_{113}(M)\,B_{113}(N)$, so
 \[
 B_{113}(M_0)=99\cdot 2^{11}=30,\qquad B_{113}(M_1)=99\cdot 99=83 .
 \]
\item $M_0$ and $M_1$ are homeomorphic.
\end{enumerate}
Consequently $M_0$ and $M_1$ are homeomorphic but not PL homeomorphic, and
their smoothings are not diffeomorphic.
\end{theorem}

Indeed $2^{11}\equiv14$, $99\cdot14\equiv30$ and $99^2\equiv83\pmod{113}$. The
new input is the inequality $B_{113}(X_K)\neq14=B_{113}(X_H)^{11}$. At the prime
$257$ the same computation gives $B_{257}(X_K)=8$; both $99\in\F_{113}$ and
$8\in\F_{257}$ are the residue of $-2^{11}$.

The manifold $X_R$ is PL homeomorphic to $\RP^4$
(Proposition~\ref{prop:rp4}). According to the constructions documented in
Regina~7.4.1, $X_H$ and $X_K$ are Burke's triangulations
of the standard $S^2\times S^2$ and K3 surface \cite{Burke,Regina}; with this
identification, $M_1$ and $M_0$ are Kreck's manifolds.
The homeomorphism statement in Theorem~\ref{thm:main}(c) uses the manifold
and orientation checks together with the fundamental groups and intersection
forms computed from the triangulations in Section~\ref{sec:topology}.
Section~\ref{sec:sum-triangulations} describes triangulations of $M_0$ and
$M_1$ with $262$ and $90$ pentachora.

\begin{corollary}[Stable non-diffeomorphism]\label{cor:stable}
For every $k\ge0$, the manifolds $M_0\#k(S^2\times S^2)$ and
$M_1\#k(S^2\times S^2)$ are not PL homeomorphic, and their compatible
smoothings are not diffeomorphic.
\end{corollary}
\begin{proof}
Put $H=S^2\times S^2$.
Theorem~\ref{thm:main} and Proposition~\ref{prop:product} give
\[
 B_{113}(M_0\#kH)=30\cdot 2^k,\qquad B_{113}(M_1\#kH)=83\cdot 2^k.
\]
Since $2$ is a unit in $\F_{113}$, these values are distinct for every
$k\ge0$, excluding a PL homeomorphism and hence a diffeomorphism.
\end{proof}
Kreck already proved stable non-diffeomorphism for this pair
\cite[pp.~248, 259]{Kreck}; the corollary detects the same distinction by the state sum.

\subsection{Context}
Reutter proved that semisimple \emph{oriented} $4$-dimensional topological
field theories cannot distinguish closed oriented smooth $4$-manifolds that
are homeomorphic by an orientation-preserving homeomorphism \cite{Reutter}.
This applies to the Crane--Yetter--Kauffman state sums of ribbon fusion
categories, whose value in the modular case is a function of the signature
and the Euler characteristic \cite{CY,CKY}. The state sum used here is
unoriented: it uses the time-reversal symmetry of the category, and the
manifolds in Theorem~\ref{thm:main} are nonorientable.

For closed connected $4$-manifolds with finite fundamental group,
Reutter and Schommer-Pries showed that indistinguishability by semisimple
field theories is equivalent to stable diffeomorphism. In particular, they
give unoriented theories that distinguish homeomorphic smooth manifolds
\cite{RSP}. These are finite path integrals defined in homotopy-theoretic terms.

Tata, Kobayashi, Bulmash and Barkeshli constructed state sums for fermionic
symmetry-protected phases \cite{TKBB}. They argued that their
$\mathrm{Pin}^+$ state sum carries the information of the $\eta$-invariant of
the $\mathrm{Pin}^+$ Dirac operator, which detects exotic structures
\cite{Stolz}, and described it as ``perhaps the first example of a
combinatorial state sum for a TQFT'' with this property. That argument depends
on the bordism invariance of the state sum, for which they did not have a
proof; in \cite[Section~VIII.C]{TKBB} they also raise the possibility that the
bosonic shadow detects exotic structure. We take their local tensor for the
super-modular category $\SO(3)_3$, the even part of $\SU(2)_6$, with
time-reversal symmetry and fermionic background $f=0$, prove the invariance
of the resulting state sum from the local data, and evaluate it.

Debray, Ye and Yu develop the related anomaly-indicator construction,
retaining bosonization and invertibility as conjectures, and identify the
evaluation on K3 as an important problem \cite[Section~7]{DYY}.

Ren and Willis gave an analysis-free proof that exotic compact orientable
$4$-manifolds exist, using Khovanov skein lasagna modules of knot traces
\cite{RW}; their manifolds have boundary.

To our knowledge, Theorem~\ref{thm:main} is the first separation of a closed
exotic pair obtained from direct tensor contractions of a finite local
Pachner-invariant state sum and a proved gluing formula.
The contractions evaluate the three summands;
the connected-sum identity gives the values on the pair.

\subsection{Structure of the proof}
\begin{enumerate}[label=(\roman*)]
\item \emph{Invariance} (Sections~\ref{sec:statesum}--\ref{sec:refine}). A
 positivity argument derives every ordered Pachner identity from the isometry
 identities of a single $4$-simplex and one closed contraction. An untwisting
 identity extends these to the orientation background needed on
 nonorientable manifolds, and a gauge identity removes the dependence on the
 frames. Stellar subdivisions connect generalised triangulations with
 simplicial complexes, and different branchings with each other.
\item \emph{Triangulations without branching} (Section~\ref{sec:reorder}). The
 triangulation $X_K$ admits no branching. We give the basis changes for
 re-ordering the vertices of a tetrahedron; with them the oriented state sum
 can be evaluated with arbitrary local vertex orders.
\item \emph{Gluing and values} (Sections~\ref{sec:gluing}--\ref{sec:values}).
 A cap and a cylinder identity give the product formula (b), and
 tensor-network contractions give the three values in (a).
\item \emph{Topology} (Section~\ref{sec:topology}). The vertex links,
 fundamental groups and intersection forms of the three triangulations,
 together with Freedman's theorem and Kreck's orientation-reversal argument,
 give (c).
\end{enumerate}

\subsection{Computations}
Several steps are identities between tensors with finitely many entries, or
properties of the three triangulations, and were verified by computer. These
are \eqref{eq:isometry}, \eqref{eq:C6} and \eqref{eq:T2}--\eqref{eq:T4},
verified in exact arithmetic in $\cR$; the reordering identities of
Section~\ref{sec:reorder} and the cap and cylinder identities of
Section~\ref{sec:gluing}, verified over the stated finite fields; the three
values of Section~\ref{sec:values}, with $B(X_H)=2$ computed in $\cR$;
and the facts about the triangulations used in Section~\ref{sec:topology}.
These are finite premises of the proof. Tensor identities are compared in
every coordinate. The direct comparisons of Remark~\ref{rem:direct}
check particular Pachner identities separately from the positivity
argument; they share the local tensor data. The second-prime computations
establish the corresponding statements over $\F_{257}$; the distinction
in Theorem~\ref{thm:main} uses $\F_{113}$.
Appendix~\ref{app:comp} lists the computations. The accompanying
\texttt{anc/} directory contains the programs, their required input data,
and the retained result records listed in its README.

\section{The local data}\label{sec:data}

\subsection{Fusion rules and dimensions}
The label set is $\cL=\{0,2,4,6\}$ (doubled spins), with fusion multiplicities
\[
 \N_{ab}^c=1 \iff |a-b|\le c\le\min(a+b,12-a-b),\qquad \N_{ab}^c=0 \text{ otherwise}.
\]
All labels are self-dual, and $6$ is a transparent fermion. Put
$u=\sqrt{1+\sqrt2}>0$. The quantum dimensions and the global dimension are
\[
 (d_0,d_2,d_4,d_6)=(1,u^2,u^2,1),\qquad D^2=\sum_a d_a^2=8+4\sqrt2=4(1+u^2),\quad D>0.
\]
The coefficients below lie in $\cR=\Z[\tfrac12,u,i]/(u^4-2u^2-1,\;i^2+1)$, with
$D$ adjoined if an odd power of $D$ is needed. Formal complex conjugation fixes
$u$ and $D$ and sends $i\mapsto-i$.

\subsection{\texorpdfstring{$F$ and $R$}{F and R}}
Let $r=\sqrt{2+\sqrt2}$ and $([0],\dots,[7])=(0,1,r,u^2,\sqrt2\,r,u^2,r,1)$, the
quantum integers at $q=e^{\pi i/8}$. Write $[0]!=1$ and
$[n]!=\prod_{j=1}^n[j]$, and take positive real square roots in
$\Delta$ and the dimension factors. For an admissible triple put
\[
 \Delta(a,b,c)^2=\frac{[\frac{a+b-c}{2}]!\,[\frac{a-b+c}{2}]!\,[\frac{-a+b+c}{2}]!}{[\frac{a+b+c}{2}+1]!}.
\]
Write $F(a,b,c;q;e,h)=(F^{abc}_q)_{eh}$. It vanishes unless $(a,b,e)$, $(e,c,q)$,
$(b,c,h)$ and $(a,h,q)$ are admissible, in which case
\[
 \begin{aligned}
F(a,b,c;q;e,h)={}&(-1)^{\frac{a+b+c+q}{2}}\sqrt{[e+1][h+1]}\,
\Delta(a,b,e)\Delta(c,q,e)\Delta(b,c,h)\Delta(a,q,h)\\
&\mathrel{\phantom{=}}\cdot
\sum_{z}\frac{(-1)^z[z+1]!}{\prod_{j=1}^4[z-A_j]!\prod_{j=1}^3[C_j-z]!}.
\end{aligned}
\]
with $A=(\frac{a+b+e}2,\frac{c+q+e}2,\frac{b+c+h}2,\frac{a+q+h}2)$,
$C=(\frac{a+b+c+q}2,\frac{a+c+e+h}2,\frac{b+q+e+h}2)$, and $z$ running from
$\max A$ to $\min(C_1,C_2,C_3,6)$. With $\zeta_8=(1+i)/\sqrt2$,
\[
 R(a,b;c)=(-1)^{\frac{a+b-c}2}\,\zeta_8^{\,(c(c+2)-a(a+2)-b(b+2))/8}
\]
on admissible triples, and $R=0$ otherwise. There are $224$ nonzero $F$ and
$24$ nonzero $R$. The tables satisfy the pentagon and hexagon equations,
unitarity and ribbon balance.

\subsection{Time reversal}
The symmetry $\mathbf T$ acts by $T(0)=0$, $T(2)=4$, $T(4)=2$, $T(6)=6$. The phase
$U(a,b;c)=U_{\mathbf T}(a,b;c)$ vanishes on inadmissible triples. It equals $i$
on $(2,4,6),(4,6,2),(6,2,4),(2,2,2),(4,4,4)$. It equals $-i$ on
$(2,6,4),(6,4,2),(4,2,6)$ and on all permutations of $(2,2,4)$ and $(2,4,4)$, and
it equals $1$ on all other admissible triples. Finally, $e_a:=\eta_a(\mathbf T,\mathbf T)$
equals $-1$ for $a=6$ and $1$ otherwise. Write $\UT(a,b;c):=U(Ta,Tb;Tc)$. The
data satisfy the following identities, the first whenever its four fusion
triples are admissible and the other two on admissible triples.
\begin{align}
 F(Ta,Tb,Tc;Tq;Te,Th)&=\ov{F(a,b,c;q;e,h)}\;\frac{\UT(b,c;h)\,\UT(a,h;q)}{\UT(a,b;e)\,\UT(e,c;q)},\label{eq:T2}\\
 \frac{U(Tb,Ta;Tc)}{U(Ta,Tb;Tc)}\,R(Ta,Tb;Tc)&=\ov{R(a,b;c)},\label{eq:T3}\\
 U(a,b;c)\,\ov{U(Ta,Tb;Tc)}&=e_ae_b/e_c .\label{eq:T4}
\end{align}

\subsection{Specialisations}
The defining relations have solutions in the two finite fields we use:
\[
\begin{array}{c|ccccc}
 p & u & i & \sqrt2=u^2-1 & D & D^2\\\hline
 113 & 17 & 15 & 62 & 16 & 30\\
 257 & 33 & 16 & 60 & 48 & 248
\end{array}
\]
Every denominator occurring in the tables is a unit at these primes. The table
of a coefficient and that of its formal conjugate are reduced separately; we
never assume an automorphism of $\F_p$ that sends $i$ to $-i$.

\section{The state sum}\label{sec:statesum}

\subsection{Triangulations}
A \emph{generalised triangulation} is a finite set of $4$-simplices with affine
identifications of facets in pairs. A \emph{branching} is a total order of the
vertices of each $4$-simplex, compatible with all facet identifications. We
assume throughout that open faces are embedded, that every face has trivial
stabiliser (no face is identified with itself by a nontrivial symmetry), and
that the link of every face is a PL sphere, so that the realisation is a
closed PL $4$-manifold. Faces are the cells of the realisation; different
faces may have the same vertices. Each triangle $ijk$ (with $i<j<k$) carries
a label $a_{ijk}\in\cL$, and each tetrahedron $ijkl$ carries a channel
$b_{ijkl}\in\cL$.

\subsection{Orientation background}
Choose a local orientation, called a \emph{frame}, at each vertex of $K$.
Define $g_{ij}\in\Z/2$ by transporting the frame along the edge $ij$ and
comparing it with the frame at the terminal vertex. Thus $g$ is flat
($g_{ij}+g_{jk}=g_{ik}$ on each triangle) and represents $w_1$.
An edge whose two ends are the same vertex can have $g_{ij}=1$, since the
comparison includes the transport along the edge.
Labels of triangle $ijk$ and tetrahedron $ijkl$ are
expressed in the frames of their last vertices $k$ and $l$. Each pentachoron
$\sigma$ carries a sign $\epsilon_\sigma=\pm1$, which compares its local order
with the frame at its last vertex. Writing $p(\sigma,\tau)$ for the position of
the vertex of $\sigma$ omitted by $\tau$, the signs are compatible with $g$ when,
for the two pentachora $\sigma,\sigma'$ meeting along a tetrahedron $\tau$,
\begin{equation}\label{eq:orient}
 \epsilon_\sigma(-1)^{p(\sigma,\tau)+g_{l_\tau m_\sigma}}=
 -\epsilon_{\sigma'}(-1)^{p(\sigma',\tau)+g_{l_\tau m_{\sigma'}}}.
\end{equation}
Here $m_\sigma$ is the last vertex of $\sigma$ and $l_\tau$ that of $\tau$.
On an oriented manifold we may take $g=0$, and then $\epsilon_\sigma$ is the
usual comparison of the order with the orientation.

\subsection{The local tensor}
The tetrahedron channel is constrained by
$\N_{a_{ijl},a_{jkl}}^{b_{ijkl}}=\N_{a_{ikl},\,T^{g_{kl}}a_{ijk}}^{b_{ijkl}}=1$. For a
positively signed ordered pentachoron $01234$,
\begin{equation}\label{eq:Z}
\begin{split}
Z^+_g(01234)= \Phi\sum_{x,y}d_x\;&
F(a_{024},a_{234},a'_{012};x;b_{0234},y)\,R(a'_{012},a_{234};y)\\
&\cdot\ov{F(a_{024},a'_{012},a_{234};x;b_{0124},y)}\\
&\cdot F(a_{014},a_{124},a_{234};x;b_{0124},b_{1234})\,
\ov{F(a_{014},a_{134},T^{g_{34}}a_{123};x;b_{0134},b_{1234})}\\
&\cdot F(a_{034},T^{g_{34}}a_{013},T^{g_{34}}a_{123};x;b_{0134},T^{g_{34}}b_{0123})\\
&\cdot\ov{F(a_{034},T^{g_{34}}a_{023},a'_{012};x;b_{0234},T^{g_{34}}b_{0123})},
\end{split}
\end{equation}
where $a'_{012}=T^{g_{24}}a_{012}$ and
\[
 \Phi=e_{a_{012}}^{\,g_{23}g_{34}}\;
 \Bigl[\frac{U_{g_{34}}(a_{013},a_{123};b_{0123})}{U_{g_{34}}(a_{023},T^{g_{23}}a_{012};b_{0123})}\Bigr]^{\ast g_{34}},
 \qquad U_0=1,\ U_1=U,
\]
and where $z^{\ast0}=z$ and $z^{\ast1}=\ov z$.
For a negatively signed pentachoron one takes $Z^-_g=\ov{Z^+_g}$. At $g=0$
we write $W:=Z_0^+$; this is the tensor of
\cite[arXiv v2, Eq.~(97)]{TKBB} with $f=0$.

\begin{remark}\label{rem:typo}
In the second $F$-symbol of \eqref{eq:Z} the argument
$a'_{012}=T^{g_{24}}a_{012}$ is forced by the neighbouring $R$-symbol and by
the channel $b_{0124}$, which involve $a'_{012}$. The formula printed in
\cite[arXiv v2, Eq.~(97)]{TKBB} has $a_{012}$ at this place; the two agree
for $g=0$. Equation~(96) there gives the diagrammatic normalisation.
\end{remark}

\subsection{The closed sum}
For a branched generalised triangulation $K$ with compatible $(g,\epsilon)$, put
\begin{equation}\label{eq:B}
 B(K)=D^{\,2(N_0-N_1)-\chi(K)}\sum_{a,b}
 \frac{\prod_{t\in K_2}d_{a_t}}{\prod_{\tau\in K_3}d_{b_\tau}}
 \prod_{\sigma\in K_4}Z_{g,\sigma}^{\epsilon_\sigma},
\end{equation}
where $N_i$ is the number of $i$-simplices. The coefficients lie in $\cR[D]$,
and $B_p$ denotes the image under the specialisation of
Section~\ref{sec:data}.

\begin{theorem}\label{thm:invariance}
$B$, and hence each $B_p$, depends only on the PL homeomorphism type of the
closed $4$-manifold $|K|$. It is independent of the triangulation, the
branching, the frames and the representative $g$ of $w_1$.
\end{theorem}

The proof occupies Sections~\ref{sec:pachner}--\ref{sec:refine}.

\section{Pachner identities from unitarity}\label{sec:pachner}

In this section $g=0$, and we work in the real field $\mathbb K=\Q(u,D)\subset\mathbb R$
with $\mathbb K(i)\subset\C$. Here every $d_a$, every $\sqrt{d_a}$ and $D$ are positive,
and formal conjugation is complex conjugation.

\subsection{Boundary vectors}
Let $X$ be a triangulated oriented $4$-dimensional piece with boundary. Let
$\cH(\partial X)$ be the finite-dimensional $\mathbb K(i)$-vector space with
orthonormal basis the
fusion-admissible labellings $\lambda$ of the boundary triangles and
tetrahedra. Define
\begin{equation}\label{eq:Psi}
 \Psi_X(\lambda)=D^{E(X)}\sqrt{\mu_{\partial X}(\lambda)}
 \sum_{\text{interior labels}}\frac{\prod_{\text{int.\ }t}d_{a_t}}{\prod_{\text{int.\ }\tau}d_{b_\tau}}
 \prod_{\sigma\subset X}W_\sigma^{\epsilon_\sigma},
\end{equation}
where $\mu_{\partial X}$ is the product of the boundary triangle dimensions
divided by the product of the boundary tetrahedron dimensions, and
\[
 E(X)=2\bigl(N_0(X)-N_1(X)\bigr)-\bigl(N_0(\partial X)-N_1(\partial X)\bigr)-\chi(X).
\]
If two pieces are glued along their whole common boundary, the square-root
weights combine to interior weights and the exponents add up to the closed
exponent. Hence the closed sum is the bilinear pairing of the two boundary
vectors. Reversing all orientations complex-conjugates $\Psi_X$.

\subsection{Attachment operators}
Let $S$ be a nonempty proper set of facets of the ordered $4$-simplex, $P_S$ their
union (a $3$-ball), $\bar S$ the complement, and $\Gamma=\partial P_S=\partial P_{\bar S}$.
For a labelling $e$ of the triangles of $\Gamma$, let $\cH_S(e)$ have as
orthonormal basis the admissible labellings $x$ of the interior triangles and the
tetrahedra of $P_S$. Let $\mu_S(x)$ be the product of the interior triangle
dimensions of $P_S$ divided by the product of its tetrahedron dimensions. Put
$\kappa_1=\kappa_4=3$, $\kappa_2=\kappa_3=1$, and for $r=|S|$
\[
 A_S^\epsilon(y,x;e)=D^{-\kappa_r}\sqrt{\mu_S(x)\,\mu_{\bar S}(y)}\;W^\epsilon(x,y,e)
 \colon\ \cH_S(e)\to\cH_{\bar S}(e).
\]
Attaching a pentachoron to a piece $X$ along a copy of $P_S$ in $\partial X$ acts on
boundary vectors by $\Psi_X\mapsto(A_S^\epsilon\otimes\mathrm{id})\Psi_X$. Indeed,
the face counts of the attachment give $\Delta E=-\kappa_r$, and the labels of
$\partial X$ outside $P_S$ are fixed parameters.

\begin{lemma}[finite isometry identities]\label{lem:isometry}
For each of the five singletons and the ten two-element sets $S$, for both
signs $\epsilon$, and for every interface labelling $e$,
\begin{equation}\label{eq:isometry}
 (A_S^\epsilon)^\dagger A_S^\epsilon=\mathrm{id}_{\cH_S(e)} .
\end{equation}
Equivalently, gluing two copies of the ordered pentachoron with opposite signs
along $\bar S$, and summing all labels except those of $P_S$ and $\Gamma$, gives
$D^{2\kappa_r}\mu_S(x)^{-1}\delta_{x,x'}$ on admissible states and $0$ elsewhere.
\end{lemma}

\begin{proof}
The fifteen identities for $\epsilon=+1$ were computed in exact arithmetic
in $\cR$, comparing all coordinates; formal conjugation gives $\epsilon=-1$.
The result has $160$ nonzero entries among $4^6$ coordinates for
$|S|=1$, and $7424$ among $4^{12}$ for $|S|=2$. All $30$ sign/set cases were
also checked over each of $\F_{113}$ and $\F_{257}$.
\end{proof}

\begin{lemma}\label{lem:contraction}
Every $A_S^\epsilon$ satisfies $\|A_S^\epsilon v\|\le\|v\|$.
\end{lemma}

\begin{proof}
For $|S|\le2$ this is Lemma~\ref{lem:isometry}. The weights are real and
symmetric, so $A^{-\epsilon}_{\bar S}=(A^\epsilon_S)^\dagger$, and for $|S|\ge3$
the operator is the adjoint of an isometry. If $A^\dagger A=1$ then
$\|y\|^2-\|A^\dagger y\|^2=\|y-AA^\dagger y\|^2\ge0$.
\end{proof}

\subsection{Norms of facet balls}
For the ordered $5$-simplex $012345$ with facets $F_j=\Delta^5\setminus\{j\}$ and a
nonempty proper subset $I\subset\{0,\dots,5\}$, let $B_I=\bigcup_{j\in I}F_j$, with
the orientations induced from $\partial\Delta^5$. Then
$B_I=\partial\Delta(I)*\Delta(I^c)$ is a $4$-ball with
$\partial B_I=\partial\Delta(I)*\partial\Delta(I^c)=\partial B_{I^c}$.

\begin{lemma}\label{lem:norm}
$\|\Psi_{B_I}\|\le1$ for every nonempty proper $I$.
\end{lemma}

\begin{proof}
For one pentachoron, choose a single facet as source. By \eqref{eq:isometry},
\[
\|\Psi_{\Delta^4}\|^2=D^{-6}\sum_{a,b,c,d,z}d_ad_bd_cd_d\,\N_{ab}^z\N_{cd}^z.
\] This equals $1$ by the identities
$\sum_{a,b}d_ad_b\N_{ab}^z=d_zD^2$ and $\sum_zd_z^2=D^2$, which follow from
the fusion rules and $d^2=1+2d$ for $d=u^2$.
Adding the facets of $I$ one at a time, the $(r+1)$-st facet meets the
union of the previous ones in exactly $r$ of its own facets, $1\le r\le4$. So
each step is an attachment, and Lemma~\ref{lem:contraction} applies.
\end{proof}

\begin{lemma}\label{lem:C6}
The closed sum on the six facets of $\partial\Delta^5$, with $f$-vector
$(6,15,20,15,6)$, is
\begin{equation}\label{eq:C6}
 C_6=D^{-20}\sum_{\text{all labels}}\frac{\prod_t d_{a_t}}{\prod_\tau d_{b_\tau}}
 \prod_{\sigma\subset\partial\Delta^5}W_\sigma^{\epsilon(\sigma)}=1 .
\end{equation}
In the basis of $\cR$ the raw sum equals $79792439296\,u^2+33051115520=(4+4u^2)^{10}=D^{20}$.
\end{lemma}

\begin{proof}
The raw sum was computed by a contraction in exact arithmetic in $\cR$.
\end{proof}

\begin{theorem}\label{thm:pachner}
For every nonempty proper $I$, $\Psi_{B_I}=\ov{\Psi_{B_{I^c}}}$ in every
boundary coordinate. Equivalently, every ordered $1$--$5$, $2$--$4$ and $3$--$3$
Pachner move preserves the boundary tensor, for both orientations and all
labels on the boundary. All $62$ ordered facet partitions are covered.
\end{theorem}

\begin{proof}
Put $L=\Psi_{B_I}$ and $R=\ov{\Psi_{B_{I^c}}}$. Gluing gives
$\langle R,L\rangle=C_6=1$, and $\|L\|,\|R\|\le1$ by Lemma~\ref{lem:norm}. Hence
\[
 0\le\|L-R\|^2=\|L\|^2+\|R\|^2-2\,\mathrm{Re}\langle R,L\rangle\le0 .
\]
After the common positive boundary weights are cancelled, the identities have
coefficients in $\cR$. The remaining factors are $D^{8}$ for $1\to5$, $D^2$ for
$2\to4$ and $1$ for $3\to3$, and they are exactly compensated by the global
normalisation in \eqref{eq:B}.
\end{proof}

Being identities in $\cR$, these specialise to every $\F_p$ of
Section~\ref{sec:data}.

\begin{remark}\label{rem:direct}
Some cases of Theorem~\ref{thm:pachner} were also verified without the
positivity argument. For $I=\{5\}$, $\{4,5\}$ and $\{3,4,5\}$ the two boundary
tensors were computed separately over $\F_{113}$ and compared in all
coordinates. They agree: for the $1$--$5$ move in both orientations ($15$
boundary labels, $411904$ nonzero entries), and with the orientation induced
from $\partial\Delta^5$ for the $2$--$4$ move ($24$ boundary labels, $914798592$
nonzero entries) and for the $3$--$3$ move ($27$ boundary labels,
$14338617344$ nonzero entries).
\end{remark}

\section{The orientation background}\label{sec:flatT}

\begin{lemma}[untwisting]\label{lem:untwist}
On an ordered pentachoron with flat $g$, choose $h$ with $g_{ij}=h_i+h_j$, and put
$A_{ijk}=T^{h_k}a_{ijk}$ and $B_{ijkl}=T^{h_l}b_{ijkl}$. Then for every fusion-admissible labelling
\[
 \bigl(Z^+_g(a,b)\bigr)^{\ast h_4}=(\delta q_h)_{01234}\;Z^+_0(A,B),
\]
where $q_h$ is the following unit-phase tetrahedral cochain
\[
 q_\tau=\begin{cases}1,& h_l=0,\\[2pt] e_{a_{ijk}}^{\,g_{kl}}\,
 \dfrac{U(a_{ikl},T^{g_{kl}}a_{ijk};b_{ijkl})}{U(a_{ijl},a_{jkl};b_{ijkl})},& h_l=1,\end{cases}
 \qquad \tau=ijkl,
\]
and $(\delta q)_{01234}=q_{1234}q_{0234}^{-1}q_{0134}q_{0124}^{-1}q_{0123}$.
\end{lemma}

\begin{proof}
For $h_4=0$, substitute $g=\delta h$ in \eqref{eq:Z}. Every argument
becomes its untwisted counterpart on $A,B$, the four tetrahedra
containing vertex $4$ have $q=1$, and $q_{0123}$ is precisely $\Phi$.
Thus the identity holds term by term.

For the other case we first show covariance under a uniform $T$. Recall
$\UT(a,b;c)=U(Ta,Tb;Tc)$ from Section~\ref{sec:data}. Applying
\eqref{eq:T2}--\eqref{eq:T3} to all six $F$ factors and the $R$ factor
of $\ov{Z_0^+(Ta,Tb)}$, and relabelling the summed labels by $T$,
cancels every $U$ factor involving a summed label. The residual monomial is
\[
\begin{aligned}
&\frac{\UT(a_{024},a_{234};b_{0234})}{\UT(a_{034},a_{023};b_{0234})}\cdot
\frac{\UT(a_{014},a_{124};b_{0124})}{\UT(a_{024},a_{012};b_{0124})}\cdot
\frac{\UT(a_{134},a_{123};b_{1234})}{\UT(a_{124},a_{234};b_{1234})}\\
&\quad\cdot\frac{\UT(a_{034},a_{013};b_{0134})}{\UT(a_{014},a_{134};b_{0134})}\cdot
\frac{\UT(a_{023},a_{012};b_{0123})}{\UT(a_{013},a_{123};b_{0123})}.
\end{aligned}
\]
Define
\[
\alpha_U(a,b)_{ijkl}
=\frac{U(a_{ijl},a_{jkl};b_{ijkl})}
       {U(a_{ikl},a_{ijk};b_{ijkl})}.
\]
The monomial is $(\delta\alpha_U(Ta,Tb))^{-1}$. Therefore
\begin{equation}\label{eq:uniform-T}
\ov{Z_0^+(Ta,Tb)}
=\frac{Z_0^+(a,b)}{\delta\alpha_U(Ta,Tb)},\qquad
\ov{Z_0^+(a,b)}
=\frac{Z_0^+(Ta,Tb)}{\delta\alpha_U(a,b)}.
\end{equation}
All factors divided here are unit phases.

If $h_4=1$, put $\bar h=h+1$ and apply the proved case to $\bar h$,
whose untwisted labels are $TA,TB$. Set $r_{ijk}=e_{a_{ijk}}^{1-h_k}$.
Equation~\eqref{eq:T4} gives on each tetrahedron
\[
q_\tau(h)q_\tau(\bar h)\alpha_U(TA,TB)_\tau=(\delta r)_\tau.
\]
To verify this, put
\begin{equation}\label{eq:abbrev}
 e=e_{a_{ijk}},\qquad
 H=\frac{e_{a_{ijl}}e_{a_{jkl}}}{e_{a_{ikl}}e_{a_{ijk}}},\qquad
 \gamma=g_{kl},\qquad
 \alpha=\frac{U(a_{ijl},a_{jkl};b_{ijkl})}
 {U(a_{ikl},T^{\gamma}a_{ijk};b_{ijkl})}.
\end{equation}
The product of the two $q$'s is $e^\gamma/\alpha$.
For $h_l=0$ the other two expressions are
$\alpha_U(TA,TB)=H\alpha$ and $\delta r=He^\gamma$;
for $h_l=1$ they are $\alpha$ and $e^\gamma$. Applying $\delta$
eliminates $\delta r$, since $\delta^2r=1$. Conjugating the
$\bar h$ identity and using \eqref{eq:uniform-T} now proves the claim.
\end{proof}

\begin{corollary}\label{cor:decorated}
Every ordered Pachner identity holds with a flat background $g$.
\end{corollary}

\begin{proof}
The initial ball $B_I=\partial\Delta(I)*\Delta(I^c)$ is a cone on any
$v\in I^c$. Set $h_v=0$ and $h_i=g_{vi}$ for its other vertices.
Flatness on triangles $vij$ gives $g_{ij}=h_i+h_j$ on every existing
edge. Assign an arbitrary $h$ to a new vertex, if present, and give all
new edges these same differences. This supplies one primitive for
both sides.

Choose an ordinary orientation of the ball and write its incidence
signs as $\epsilon^0_\sigma$. Compatibility with the local frames says
$\epsilon_\sigma=\epsilon^0_\sigma(-1)^{h_{m_\sigma}}$, after a possible
uniform change of $h$. Lemma~\ref{lem:untwist}, conjugated when
$\epsilon^0_\sigma=-1$, replaces each actual tensor by the ordinary
untwisted tensor times $((\delta q_h)_\sigma)^{\epsilon^0_\sigma}$.
Interior tetrahedral phases cancel in opposite incidence signs;
the boundary phase is identical for the two balls. Relabelling by
$T^{h}$ is a bijection and preserves dimensions, so
Theorem~\ref{thm:pachner} gives the result.
\end{proof}

\begin{lemma}[frames]\label{lem:frames}
Changing the frames by a vertex function $t$ replaces $g$ by $g+\delta t$,
the labels by $a'_{ijk}=T^{t_k}a_{ijk}$ and $b'_{ijkl}=T^{t_l}b_{ijkl}$, and the
signs by $\epsilon'_\sigma=\epsilon_\sigma(-1)^{t_{m_\sigma}}$. This does not change
the closed sum \eqref{eq:B}. In particular, for $g=0$ the closed sum is
invariant under reversal of the orientation.
\end{lemma}

\begin{proof}
For $\tau=ijkl$ let $e$, $H$, $\gamma$ and $\alpha$ be as in \eqref{eq:abbrev}, and
put $\mu=t_k$ and $\nu=t_l$. On fusion-admissible labellings define the unit
phase
\[
 \beta_\tau=
 \begin{cases}
 e^{\gamma\mu},&\nu=0,\\
 e^{\gamma\mu+\gamma+\mu+1}/(H\alpha),&\nu=1.
 \end{cases}
\]
It depends only on the data of the tetrahedron. The local identity we need is
\begin{equation}\label{eq:gauge-local}
\begin{aligned}
 \bigl(Z^+_{g'}(a',b')\bigr)^{\ast t_4}
   &=(\delta_g\beta)_{01234}\,Z_g^+(a,b),\\
 (\delta_g\beta)_{01234}
   &=\beta_{1234}\beta_{0234}^{-1}\beta_{0134}
      \beta_{0124}^{-1}\beta_{0123}^{\ast g_{34}}.
\end{aligned}
\end{equation}
To verify it, choose $h$ on this pentachoron with
$g=\delta h$ and put $c_{ijk}=e_{a_{ijk}}^{h_k t_k}$.
Equation~\eqref{eq:T4} gives $\alpha'=H^\nu\alpha$, while substitution
in the definition of $q$ gives
\[
 \frac{q_\tau(h+t;a',b')}{q_\tau(h;a,b)}
     =\beta_\tau^{\ast h_l}(\delta c)_\tau,
 \qquad
 (\delta c)_\tau=H^{h_l\nu}e^{h_l\nu+h_k\mu}.
\]
For $(h_l,\nu)=(0,0),(0,1),(1,0),(1,1)$, the quotient on the left is,
respectively,
\[
 1,\qquad e^{\gamma+\mu+1}/(H\alpha),\qquad e^\mu,\qquad e^\gamma\alpha,
\]
which agrees with the right-hand side in all four cases. Apply $\delta$, use
$\delta^2c=1$, and apply Lemma~\ref{lem:untwist} for $h$ and $h+t$.
The untwisted labels agree. Transport from the last vertex of each
tetrahedron to vertex $4$ gives the conjugation of $\beta_{0123}$ in
\eqref{eq:gauge-local}.

For the actual signed tensors, use
$\epsilon'_\sigma=\epsilon_\sigma(-1)^{t_{m_\sigma}}$. The total phase is
\[
 \prod_\sigma\prod_{\tau\prec\sigma}
 \beta_\tau^{\epsilon_\sigma
          (-1)^{p(\sigma,\tau)+g_{l_\tau m_\sigma}}}=1,
\]
because the two exponents at every tetrahedron are opposite by
\eqref{eq:orient}. The label substitution is a bijection preserving all
dimensions. This proves the independence of the frames; no global primitive
of $g$ was needed. Taking $t\equiv1$ leaves $g=0$ fixed and reverses all simplex signs,
which proves the orientation-reversal assertion.
\end{proof}

\section{Branchings and generalised triangulations}\label{sec:refine}

Pachner's theorem \cite{Pachner} applies to combinatorial manifolds, that is,
to genuine simplicial complexes. Our triangulations are generalised
triangulations, and the ordered identities do not yet give independence of
the branching. The following lemma supplies both connections.

\begin{lemma}[refinement]\label{lem:refine}
Let $K$ be a generalised triangulation as in Section~\ref{sec:statesum}.
Perform two rounds of stellar subdivisions of all faces in descending
dimensions $4,3,2,1$. The first round yields a regular cell complex, and the
second a genuine simplicial complex $K''$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every stellar subdivision is a composite of the ordered Pachner moves of
 Theorem~\ref{thm:pachner}. Hence $B(K)=B(K'')$ for every branched $K$, where the
 branching is transported through the ordered moves to the
 canonical branching by face dimension, and the background $g$ is
 extended by flatness.
\item On a simplicial complex, any two branchings are connected through the
 canonical branching of the barycentric subdivision. Hence $B$ is independent
 of the branching.
\end{enumerate}
\end{lemma}

\begin{proof}
Retain face occurrences and their incidences throughout: cells with the
same global vertex set need not be the same cell. After all original
faces of dimension greater than $k$ have been subdivided, each remaining
pentachoron consists of one original $k$-face occurrence followed by a
strict flag of centres of higher coface occurrences. Thus different
occurrences of the face being subdivided have been separated. Its star
is an abstract join $\sigma*L$, with remaining identifications only on
the boundary. Here $L$ is the barycentric subdivision of the original
normal link; its simplex closures are embedded.

For $k=3,2,1$, the link is respectively a $0$-, $1$-, or $2$-sphere.
Order its facets by the two-point order, a cyclic edge order, or a
shelling of the disk obtained by deleting one triangle from a
$2$-sphere, followed by that triangle. Such disk shellings exist by
induction: a boundary triangle whose boundary intersection has an
isolated vertex splits the disk into smaller disks, in one of which a
removable boundary triangle can be chosen. This also applies to
incidence complexes with parallel cells and embedded simplex closures.
Every nonempty proper prefix and complementary suffix of the resulting
link order is a ball.

Let $P,Q$ be the processed and unprocessed parts of $L$, and $F=P\cap Q$.
The intermediate star has the form
\[
 \sigma*Q\ \cup\ b*\partial\sigma*P\ \cup\ b*\sigma*F.
\]
Use augmented-complex conventions: the complex consisting of the empty
face is different from the void complex. In particular, the frontier
between the two points of a $0$-sphere contributes $b*\sigma$.
For the next link facet $\lambda$, write $C=P\cap\lambda$ as the union
of $r$ facets of $\partial\lambda$, and let $D$ be the union of the
remaining facets. The replacement
\[
 \sigma*\lambda\ \cup\ b*\sigma*C
 \quad\longleftrightarrow\quad
 b*\partial\sigma*\lambda\ \cup\ b*\sigma*D
\]
is the $(r+1)\to(5-r)$ Pachner move on the six abstract vertex
occurrences of $\sigma,\lambda,b$. The first step has $r=0$ and inserts
$b$ by a $1\to5$ move; the last has $C=\partial\lambda$.

The old common face has exactly the displayed incident pentachora.
In the two-dimensional link, a frontier edge has one unprocessed
incident triangle. If two frontier edges meet at a vertex of
$\lambda$, its unprocessed link is an interval whose endpoints are
joined by the edge supplied by $\lambda$, so it has no further edge.
The lower-dimensional cases are immediate. The new common face is
absent from the processed incidence complex. Thus all interior cells
of the move are distinct and have no exterior incidences. Impose any
ambient boundary identifications only after the full open tensor
identity, and then contract with the exterior. Equality is preserved,
as is the prescribed normalisation: only the standard distinct interior
cells are inserted or removed. The replacement moves $\lambda$ from
$Q$ to $P$, and at completion gives $b*\partial\sigma*L$. For $k=4$
there is only the initial $1\to5$ move. Only shellings of $2$-spheres are used.

One descending round is barycentric subdivision. Its flag simplices
have vertices of distinct original face dimensions; a boundary
identification preserving those dimensions and their barycentric
coefficients fixes every point. The first round therefore has embedded
simplex closures and is a regular simplicial cell complex. Its next
barycentric subdivision is the order complex of its face poset:
inclusions have no incidence multiplicity, and a chain is determined
by its vertices. This is a genuine simplicial complex.

Put $b$ after all vertices of $\sigma$ and before the higher-dimensional
face centres in $L$. Each local six-vertex model then has a compatible
order, and the endpoint has the canonical order by face dimension.
For a flat background, choose a vertex occurrence $v$ of $\sigma$ and
set $g(v,b)=0$ and $g(b,w)=g(v,w)$ on each new edge occurrence. Old
triangle flatness verifies new triangle flatness; trivial face
stabilisers ensure agreement on matching occurrences, while parallel
edges remain distinct. Other choices of the new frame are covered by
Lemma~\ref{lem:frames}.

Finally, for two initial branchings use the same descending construction
and choose $v$ by one fixed auxiliary enumeration, independent of the
branching. Carry the same old frames. The resulting canonical branching
and background agree at the endpoint. Reversing one sequence therefore
proves branching independence. This proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:invariance}]
By Lemma~\ref{lem:refine}, $B(K)$ equals $B$ of a branched simplicial complex,
independently of the branching. Pachner's theorem connects any two simplicial
triangulations of the same PL manifold by bistellar moves. An unordered move can be
given a total order of its six vertices, which extends to a global vertex order,
and Theorem~\ref{thm:pachner} with Corollary~\ref{cor:decorated} applies.
Lemma~\ref{lem:frames} removes the dependence on frames.
\end{proof}

\section{Evaluation without a branching}\label{sec:reorder}

The K3 triangulation $X_K$ admits no branching. Twelve of its triangles have all
three edges equal to one loop edge, identified cyclically, so every
orientation of that edge makes them cyclic. To evaluate the oriented sum
($g=0$) on $X_K$, we transport tetrahedron labels between vertex orders. In
this section labels are spin indices $j=0,1,2,3$ (doubled $0,2,4,6$):
$F$, $\N$ and $d$ denote the data of Section~\ref{sec:data} with every
label argument doubled. The tetrahedral legs are normalised by
\begin{equation}\label{eq:normleg}
 \widehat W=W\prod_{\tau\prec\sigma}\frac{(-1)^{j_\tau}}{\sqrt{d_{j_\tau}}},\qquad
 (\sqrt{d_j})=(1,u,u,1),
\end{equation}
so that the two factors on an interior tetrahedron multiply to its weight
$1/d_{j_\tau}$.

\subsection{The re-ordering law}
For a tetrahedron with ordered vertices, let $t_k$ be the label of the triangle
opposite position $k$. Its channel space has basis
$\cH(t)=\{f:\N_{t_1t_3}^f=\N_{t_2t_0}^f=1\}$, and $s=\pm1$ compares the order
with the orientation induced from the adjacent pentachoron. Put
$\theta_j=\zeta_8^{j(j+1)}$ (so $\theta=(1,i,-i,-1)$) and
$\omega_j=(-1)^j\zeta_8^{-j(j+1)/2}$. Swapping positions $k,k+1$ maps $\cH(t)$ to
$\cH(s_kt)$ by the matrix with entries
\begin{align*}
 C_0(s,t)_{f'f}&=(\theta_{t_3}/\theta_{t_2})^s\,F(t_0,t_3,t_1;t_2;f',f),\\
 C_1(s,t)_{f'f}&=\theta_{t_0}^{-s}(\omega_{t_1}\omega_{t_2})^{-s}\omega_{f'}^{\,s}\omega_f^{\,s}\,F(t_0,t_1,t_3;t_2;f',f),\\
 C_2(s,t)_{f'f}&=F(t_0,t_3,t_1;t_2;f',f),
\end{align*}
and replaces $s$ by $-s$. The $F$-parts and the half-twists were found from the
pentachoron tensor. Without the scalar prefactors the action is only
projective: $s_0s_1s_0$ and $s_1s_0s_1$ differ by the full twist $\theta_{t_3}^{\,s}$
of the reversed triangle. The prefactors are a solution of the $\Z/8$ linear
system expressing an honest action compatible with all pentachoron
identities.

\begin{proposition}\label{prop:reorder}
Over $\F_{113}$ and over $\F_{257}$ the following identities hold:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $C_k(-s,s_kt)\,C_k(s,t)=1$ and $C_k(-s,t)^{\mathsf T}C_k(s,t)=1$; the braid
 relations $s_0s_1s_0=s_1s_0s_1$ and $s_1s_2s_1=s_2s_1s_2$; the relation
 $s_0s_2=s_2s_0$; and the support condition. These are $3264$ checks over all
 label tuples and both signs.
\item For both orientations and each adjacent swap of the five vertices,
 \[
 \widehat W_{\text{new}}
 =\bigl(\bigotimes_{\text{3 affected facets}}C\bigr)\widehat W_{\text{old}}
 \]
 as complete tables. There are $411904$ nonzero entries at $p=113$ and $411584$ at
 $p=257$.
\end{enumerate}
\end{proposition}

By (a), transport depends only on the permutation, so (b) extends to all $120$
orders.

\begin{definition}
Fix $p\in\{113,257\}$. Let $K$ be an oriented generalised
triangulation satisfying the hypotheses of Section~\ref{sec:statesum}.
Give every pentachoron an
arbitrary local order and every tetrahedron a reference order. Transport each
of the five legs of $\widehat W_\sigma$ to the reference order, multiply one
$d_a$ for each triangle, contract, and multiply by $D^{2(N_0-N_1)-\chi}$. The
result is denoted $B'_p(K)$.
\end{definition}

\begin{proposition}\label{prop:Bprime}
For $p\in\{113,257\}$, $B'_p(K)$ is independent of all these choices. If $K$ is branched, then
$B'_p(K)=B_p(K)$. Moreover $B'_p(K)=B_p(M)$ for the closed PL manifold $M=|K|$.
\end{proposition}

\begin{proof}
Independence of the pentachoron orders follows from
Proposition~\ref{prop:reorder}(b) and path independence. Independence of the
reference orders follows from the pairing identity in (a): the two legs of a
tetrahedron carry opposite signs, and their transports cancel. On a branched
triangulation choose the branching orders throughout; then all transports are
trivial and \eqref{eq:normleg} reproduces \eqref{eq:B}. For the last
statement, run the construction of Lemma~\ref{lem:refine}. The local orders
needed for each move may be chosen freely, by order independence. Hence
$B'_p(K)=B'_p(K'')=B_p(K'')$, and Theorem~\ref{thm:invariance} applies.
\end{proof}

As a test, the transported pentachoron tensors of $X_K$ computed from Regina's
vertex labels and from two random choices of local orders coincide. On small
triangulations without branching, $B'_{113}$ takes the values $1$ on $S^4$
and $2$ on $S^2\times S^2$ for random local orders.

\section{Connected sums}\label{sec:gluing}

Throughout this section the coefficients are in $\F_{113}$, and
$B$ denotes $B_{113}$. Let $S$ be the double of a tetrahedron, a PL $3$-sphere with $f$-vector
$(4,6,4,2)$, with coordinates $\lambda=(a_{012},a_{013},a_{023},a_{123},b_0,b_1)$. Use the
boundary vectors \eqref{eq:Psi}, defined in the same way for the tensors
$Z_g^{\epsilon}$. The cap and the cylinder below carry $g=0$ and the ordinary
orientation signs.

\begin{lemma}\label{lem:cap}
The two-pentachoron cone on $S$ has boundary vector
\[
 v(\lambda)=D^{-3}\sqrt{d_{a_{012}}d_{a_{013}}d_{a_{023}}d_{a_{123}}}\;\delta_{b_0b_1}
\]
on admissible labellings, with $v^{\mathsf T}v=1$. The staircase triangulation of
$S\times[0,1]$, with $8$ pentachora and $f$-vector $(8,22,28,22,8)$, has matrix
$P=vv^{\mathsf T}$. Both identities were verified in all coordinates over $\F_{113}$
($4096$ coordinates for $v$; $160\times160$ nonzero block, all other entries zero,
for $P$).
\end{lemma}

\begin{proposition}\label{prop:product}
$B_{113}(M\#N)=B_{113}(M)\,B_{113}(N)$ for closed connected PL $4$-manifolds $M,N$.
\end{proposition}

\begin{proof}
Inside a pentachoron of a triangulation of $M$, perform four nested
$1\to5$ moves, each time choosing the next pentachoron to contain all
previously inserted centres. The tetrahedron on the four new centres has
embedded closure contained in the original open pentachoron. Choose their
frames to agree in that ball, so all its edges have $g=0$. Extend the
branchings by putting each new centre last. Cutting along it gives a piece
$X$ with $\partial X=S$. Capping $X$ with the cone on $S$ gives back a
triangulation of $M$, so $B(M)=\Psi_X^{\mathsf T}v$ by Lemma~\ref{lem:cap}. Do the
same for $N$ and glue in the cylinder. Then
$B(M\#N)=\Psi_X^{\mathsf T}P\Psi_Y=(\Psi_X^{\mathsf T}v)(v^{\mathsf T}\Psi_Y)=B(M)B(N)$.
The orientation of a summand does not matter by Lemma~\ref{lem:frames}.
\end{proof}

\subsection{Triangulations of \texorpdfstring{$M_0$ and $M_1$}{M0 and M1}}\label{sec:sum-triangulations}
The proof of Proposition~\ref{prop:product} also gives triangulations of
connected sums. In each summand perform the four nested $1\to5$ moves, cut
along the tetrahedron on the four new vertices, which produces a boundary
equal to the double of a tetrahedron, and glue the boundary spheres of two
summands. For a further summand, cut along one of the two tetrahedra of the
seam.

One $1\to5$ move changes the $f$-vector by $d=(1,5,10,10,4)$. Cutting along a
tetrahedron adds one tetrahedron, and gluing two boundary spheres removes
their $f$-vector $(4,6,4,2)$. Each connected sum therefore changes the
$f$-vector of the disjoint union by $-c=-(4,6,4,0,0)$, and
\[
\begin{aligned}
f(M_0)&=f(X_R)+11f(X_H)+48d-11c
       =(62,248,602,655,262),\\
f(M_1)&=f(X_R)+f(X_K)+8d-c
       =(31,69,196,225,90).
\end{aligned}
\]
Both have Euler characteristic $23$. The facet pairings and isomorphism
signatures of these two triangulations are part of the accompanying files.

\section{The three values}\label{sec:values}

\subsection{The contraction}
The closed sums are evaluated as tensor-network contractions over $\F_p$. Each
pentachoron contributes a tensor in the labels of its triangles and
tetrahedra, stored as the table of its nonzero entries. Two tensors are
combined by matching their common labels, and a label is summed as soon as
it occurs in no other tensor. Fixing the values of some labels splits the
sum into slices, which are evaluated separately. All arithmetic is in
integers modulo $p$.

\subsection{Values}
\begin{center}
\begin{tabular}{lccccc}
\toprule
input & $f$-vector & $E_D$ & raw sum & $B_{113}$ & remark\\
\midrule
$X_R$ & $(3,8,12,10,4)$ & $-11$ & $56$ & $99$ & branched, $g\neq0$\\
$X_H$ & $(5,6,14,15,6)$ & $-6$ & --- & $2$ & branched, computed in $\cR$\\
$X_K$ & $(24,27,108,135,54)$ & $-30$ & $32$ & $99$ & unbranched, $B'_{113}$\\
\bottomrule
\end{tabular}
\end{center}
Here $E_D=2(N_0-N_1)-\chi$, and $D^{-11}\cdot56\equiv99$ and
$D^{-30}\cdot32\equiv49\cdot32\equiv99$ in $\F_{113}$. For $X_K$ at $p=257$ the
raw sum is $143$, and $D^{-30}\equiv36$ gives $B'_{257}(X_K)=8$. By
Lemma~\ref{lem:frames}, $X_K$ with the opposite orientation has the same
value; as a test, the contraction for the reflected triangulation, a
different network, again gives the raw sum $32$ in $\F_{113}$.

The network of $X_K$ has $54$ tensors with $7$ to $15$ labels each. Along the
contraction tree used, no intermediate tensor has more than $18$ labels, and
the largest has $6.3$ million nonzero entries; the contraction takes about a
minute on a desktop computer. This is the reason for evaluating on the
unbranched $X_K$ by means of Section~\ref{sec:reorder}: for the branched
$112$-pentachoron triangulation obtained from $X_K$ by $130$ Pachner moves the
contraction trees we found have intermediate tensors with $35$ or more labels,
and for the $16$-vertex triangulation of Casella and K\"uhnel \cite{CK}, with
$f$-vector $(16,120,560,720,288)$, with about $318$ labels.

\begin{remark}
The residues $99\in\F_{113}$ and $8\in\F_{257}$ of $B(X_K)$ are both the residue
of $-2^{11}$, which suggests $B(X_K)=-2^{11}$ in $\cR$; compare $B(X_H)=2$. Two
residues do not determine an element of $\cR$, and
Theorem~\ref{thm:main} uses only $99\neq14$ in $\F_{113}$.
\end{remark}

\section{The three triangulations}\label{sec:topology}

\subsection{Manifolds}
The isomorphism signatures of $X_R$ and $X_H$ are
\[
\begin{array}{c@{\quad}l}
X_R&\texttt{eLMQcbcddcddaaaa8a8a8a8a8a},\\
X_H&\texttt{gALAMQaacdcdeeffPbgaVbaaJafbyaJafbva},
\end{array}
\]
and that of $X_K$ is the concatenation of the four lines
\begin{quote}\footnotesize\ttfamily
\noindent 2ALAMMvAwvPLQwvPwLQPMvPQQQQLQPAwwALQQAAQPPzQPPaaddceffggikqpmllsorsquxwutt\par
\noindent vxxFyyzzAABBCCDDJKIIGGHHMKLLNNOOPPQQSSUUTTVVWWXZZZ0011TbgaiaiakaqaaaMbaawa\par
\noindent UbjbabPa5ayaGauara3bmagaNaUbybNa2aRa2aibbawboaraPbJa2aKaya1aqbub2afbPaZaUb\par
\noindent cayaGawaca-aLb+aoatbfaNabagajaya1axbybrbebubgaubFbtbfaFbFbFbqbzaoaPboa
\end{quote}
Enumeration of the faces and transport of orientations give
\[
\begin{array}{c|c|c|c}
 & (f_0,f_1,f_2,f_3,f_4)&\text{orientable}&\chi\\\hline
X_R&(3,8,12,10,4)&\text{no}&1\\
X_H&(5,6,14,15,6)&\text{yes}&4\\
X_K&(24,27,108,135,54)&\text{yes}&24.
\end{array}
\]
The facet pairings and face identifications are valid, with embedded open
faces and trivial face stabilisers. Every vertex link is a
PL $3$-sphere: each link is connected to the double of
a tetrahedron by a sequence of Pachner moves, edge collapses and $2$--$0$ and
$2$--$1$ moves, whose legality is checked at each step. The sequences for the
$24$ links of $X_K$ have about $200$ moves in total, and the largest link has
$234$ tetrahedra. Hence $X_R$, $X_H$ and $X_K$ are closed PL $4$-manifolds.

\begin{proposition}\label{prop:rp4}
$X_R$ is PL homeomorphic to $\RP^4$.
\end{proposition}
\begin{proof}
The quotient of the boundary of the $5$-dimensional cross-polytope by the
antipodal map is a triangulation of $\RP^4$ with sixteen pentachora, indexed
by $s\in\{0,\ldots,15\}$. Facet $f$ of $s$ is glued to facet $f$ of
\[
\begin{cases}
s\mathbin{\mathrm{xor}}15,&f=0,\\
s\mathbin{\mathrm{xor}}2^{f-1},&1\leq f\leq4,
\end{cases}
\]
by the identity permutation of the vertices. Collapsing edge $0$ and then,
after canonical relabelling, edge $5$ are legal moves, and the result has the
isomorphism signature of $X_R$.
\end{proof}

The triangulation $X_R$ is also isomorphic to the cellulation (J3) of $\RP^4$
in \cite[arXiv v2, Appendix~J.1, Eq.~(J3)]{TKBB}.

\subsection{Fundamental groups}
Presentations of the fundamental groups are read off from the $2$-skeleta:
the edges outside a maximal tree are the generators, and the triangles give
the relators. After Tietze simplification they are
\[
\begin{aligned}
\pi_1(X_K)&=\langle a,b,c,d\mid a,c,d,db,c^3\rangle=1,\\
\pi_1(X_H)&=\langle a,b\mid b,b^{-1}a\rangle=1,\\
\pi_1(X_R)&=\langle t\mid t^2\rangle=\Z/2.
\end{aligned}
\]

\subsection{Intersection forms}
Orient $X_H$ and $X_K$. Write $D_2$ for the boundary matrix of the dual
$2$-cells and $\partial_2$ for that of the triangles. Each dual $2$-cell is a
union of flags
\[
\text{triangle}<\text{tetrahedron}<\text{pentachoron}.
\]
Choose vertex $0$ intrinsically once for each global face, transport it
through the face embeddings, and send the barycentre to that vertex.
Discard degenerate triangles. With the induced orientations of the flags this gives
a matrix $M$ from dual to primal $2$-chains. The map is a simplicial
approximation of the identity, so a dual cycle and its image are homologous.

Let $S$ be the diagonal matrix whose entry at a triangle is the orientation
of an incident pentachoron times the sign of its face-embedding permutation;
this is the intersection sign of the triangle with its dual cell, and the
computation confirms that it does not depend on the choice of the incident
pentachoron.
For a matrix $B$ whose columns are integral dual $2$-cycles one verifies
\begin{equation}\label{eq:input-pairing}
D_2B=0,\qquad \partial_2MB=0,\qquad
Q=B^{\mathsf T}SMB=Q^{\mathsf T}.
\end{equation}
Then $Q$ is the matrix of intersection numbers of the columns of $B$: a
triangle and a dual $2$-cell with different indices are disjoint, and those
with the same index meet transversally in one point with the sign in $S$.

Since $X_H$ and $X_K$ are simply connected, $H_2$ is free of rank $\chi-2$ and
its intersection form is unimodular. For $X_H$ and $X_K$ we take $B$ with $2$
and $22$ columns, found by Smith normal form, and in both cases $\det Q=-1$.
A sublattice of index $m$ has Gram determinant $m^2$ times that of the
lattice. Hence $m=1$, and the columns of $B$ are a basis of $H_2$.

For $X_H$ the result is
\[
Q_H=\begin{pmatrix}-4&1\\1&0\end{pmatrix}
\cong H:=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
by replacing the first basis vector $e$ by $e+2f$. For $X_K$ the
$22\times22$ matrix $Q_K$ is even, and a rational congruence diagonalises it
with three positive and nineteen negative entries. Consequently
\[
\det Q_K=-1,\quad \sigma(Q_K)=-16,\quad
Q_K\cong(-E_8)^{\oplus2}\oplus3H
\]
by the classification of indefinite even unimodular forms \cite{MH}. The
vertex links, fundamental groups and intersection forms obtained here agree
with the output of Regina's own routines.

\subsection{Homeomorphism}
By Freedman's classification, every even unimodular form is realised by a
closed simply connected topological $4$-manifold, and two such oriented
manifolds with isometric forms are homeomorphic by an orientation-preserving
homeomorphism \cite{Freedman,FQ}. Their Kirby--Siebenmann invariant is
$\sigma/8\bmod2$.

\begin{lemma}[Kreck]\label{lem:kreck}
If $N$ is a closed connected nonorientable $4$-manifold and $A$ is closed,
connected and oriented, then $N\#A\cong_{\mathrm{TOP}}N\#(-A)$, also inside an
iterated connected sum with other summands fixed.
\end{lemma}
\begin{proof}
Move the attaching ball of $A$ around an orientation-reversing loop in $N$,
avoiding the other attaching balls. It returns with the opposite local
orientation, which changes the gluing to the one for $-A$. Isotopy extension
gives the homeomorphism \cite[p.~247]{Kreck}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}(c)]
Let $E$ be the closed simply connected topological manifold with form $E_8$,
and let $Y=S^2\times S^2$. The fundamental groups and intersection forms
computed above give
\[
X_H\cong_{\mathrm{TOP}}Y,\qquad
X_K\cong_{\mathrm{TOP}}(-E)\#(-E)\#3Y .
\]
Lemma~\ref{lem:kreck} reverses one summand $E$ after taking the connected sum
with $X_R$:
\[
X_R\#X_K\cong_{\mathrm{TOP}}X_R\#E\#(-E)\#3Y.
\]
The simply connected manifold $E\#(-E)$ has the form
$E_8\oplus(-E_8)\cong8H$ \cite{MH} and Kirby--Siebenmann invariant $1+1=0$, so
it is homeomorphic to $8Y$. Therefore
\[
M_1\cong_{\mathrm{TOP}}X_R\#11Y\cong_{\mathrm{TOP}}M_0.
\]
These are topological decompositions; the manifold $E$ is not PL.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Part (a) is Section~\ref{sec:values}, together with
Proposition~\ref{prop:Bprime} for $X_K$. Part (b) is
Proposition~\ref{prop:product}, and part (c) was just proved. A PL
homeomorphism between $M_0$ and $M_1$ would give
$B_{113}(M_0)=B_{113}(M_1)$ by Theorem~\ref{thm:invariance}, contradicting
$30\neq83$. Every closed PL $4$-manifold has a compatible smooth structure,
and a diffeomorphism between compatible smoothings would induce a PL
homeomorphism.
\end{proof}

\subsection{Kreck's manifolds}\label{sec:provenance}
The Regina~7.4.1 source records that $X_H$ and $X_K$ were constructed by
Burke from Kirby diagrams of the standard $S^2\times S^2$ and K3 surface,
followed by simplification \cite{Burke,Regina}. This documented construction
is the PL identification used in calling $M_1$ and $M_0$ Kreck's manifolds;
the intrinsic checks above establish their topological types.
The $54$-pentachoron triangulation of K3 printed in
\cite[arXiv v1, Appendix~D.1]{Burke} has $f$-vector $(25,30,110,135,54)$
and is a different triangulation. The accompanying files give no
Pachner-move path between it and $X_K$.

\section{Discussion}

\begin{enumerate}[label=(\arabic*)]
\item \emph{Nonorientability.} The oriented summands $X_K$ and $\#11X_H$
 have different intersection forms, so their distinct values alone do not
 exhibit an exotic pair. The connected sum
 with $X_R$ makes them homeomorphic by the homeomorphism argument above, and the values
 remain different because $B_{113}(X_R)\neq0$. This is consistent with
 Reutter's obstruction for oriented semisimple theories \cite{Reutter}.
\item \emph{Local data only.} The invariance of $B$ is proved from identities
 between $F$-, $R$- and time-reversal data, and its values are computed from the
 definition. Rokhlin's theorem, $\mathrm{Pin}^+$ bordism and the
 $\eta$-invariant do not enter.
\item \emph{Feasibility.} The re-ordering law of Section~\ref{sec:reorder} is
 what makes the evaluation on K3 possible: it allows the $54$-pentachoron
 triangulation $X_K$, which has no branching.
\item \emph{Questions.} Is $B(X_K)=-2^{11}$ in $\cR$? Can the state sum be
 evaluated on a triangulation of the Cappell--Shaneson fake $\RP^4$
 \cite{CS}? Do other super-modular categories, or a nonzero fermionic
 background $f$, distinguish further exotic pairs?
\end{enumerate}

\subsection*{Acknowledgements}
The author thanks Matthias Kreck and David Yetter for discussions.
The programs and several drafts of the arguments were developed with the
assistance of the AI systems ChatGPT (OpenAI) and Claude (Anthropic).

\appendix

\section{Computations}\label{app:comp}

The following statements were verified by computer. ``Exact'' means
arithmetic in $\cR$.
\begin{center}
\begin{tabular}{>{\raggedright\arraybackslash}p{0.40\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}}
\toprule
statement & arithmetic & size\\
\midrule
pentagon, hexagon, unitarity (Section~\ref{sec:data})
  & exact & all label tuples; $224$ nonzero $F$, $24$ nonzero $R$\\
time reversal \eqref{eq:T2}--\eqref{eq:T4} & exact & all label tuples\\
isometries \eqref{eq:isometry}
  & exact, $\F_{113}$, $\F_{257}$ & $15$ exact cases plus conjugation; $30$ per prime\\
closed value \eqref{eq:C6} & exact, $\F_{113}$, $\F_{257}$ & $6$ pentachora\\
Pachner identities (Remark~\ref{rem:direct}) & $\F_{113}$ & up to $4^{27}$ coordinates\\
re-ordering (Proposition~\ref{prop:reorder})
  & $\F_{113}$, $\F_{257}$ & $3264$ identities, $8$ tables\\
cap and cylinder (Lemma~\ref{lem:cap}) & $\F_{113}$ & $2$ and $8$ pentachora\\
$B(X_R)$ & $\F_{113}$ & $4$ pentachora, $256$ slices\\
$B(X_H)$ & exact & $6$ pentachora\\
$B'(X_K)$ & $\F_{113}$, $\F_{257}$ & $54$ pentachora\\
links, $\pi_1$, intersection forms (Section~\ref{sec:topology})
  & integers and rationals & $3$ triangulations\\
\bottomrule
\end{tabular}
\end{center}

The exact computations represent an element of $\cR$ by its coefficients in
the basis $u^ji^k$, which are dyadic rationals with arbitrary-precision
numerators. The contractions over $\F_p$ store a tensor as the table of its
nonzero entries, with the labels packed into a $64$-bit key, two bits for each
label, and combine two tensors by a hash join on their common labels.
Coefficients are integers in $[0,p-1]$; floating-point numbers are used only
to estimate table sizes. For $X_K$ at $p=113$ the input tensors have at most
$425856$ nonzero entries, the intermediate tensors at most $6298368$, and the
largest join has $110043392$ matching pairs. The program was compared with
brute-force summation on small networks.

The computations were run with Python~3.12, SymPy~1.14, Regina~7.4.1
\cite{Regina}, GMP and a C++17 compiler with OpenMP. Contraction trees were
found with cotengra \cite{cotengra}. The accompanying README gives the
reproduction commands and identifies the retained outputs.

\end{document}